\documentclass[11pt,a4paper,oneside,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[a4paper,textwidth=157mm,top=27mm,bottom=27mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{17,73,94}
\usepackage[unicode,colorlinks,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Counting number fields of all degrees by discriminant},
  pdfsubject={Algebraic number theory},
  pdfkeywords={number fields, discriminant, local rings, interpolation, determinant method}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\OO}{\mathcal O}
\newcommand{\rd}{\operatorname{rd}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\N}{\mathrm N}
\newcommand{\e}{\mathrm e}
\newcommand{\house}[1]{\lVert #1\rVert_\infty}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.05em:#1}}

\title[Counting number fields of all degrees]{Counting number fields of all degrees by discriminant}
\author{Wenxuan Chen}
\thanks{ORCID \href{https://orcid.org/0009-0007-1108-7147}{0009-0007-1108-7147}.}
\date{17 December 2026}

\hypersetup{pdfauthor={Wenxuan Chen},pdftitle={Counting number fields of all degrees by discriminant}}
\makeatletter
\renewcommand{\@settitle}{\begin{center}\Large\bfseries \@title\par\end{center}}
\renewcommand{\@setauthors}{\vskip9pt\begin{center}\large
  \href{https://orcid.org/0009-0007-1108-7147}{\authors}\par\end{center}\vskip10pt}
\makeatother
\begin{document}
\begin{abstract}
We prove that at most $D^{8\log\log D}$ number fields in a fixed
algebraic closure of $\Q$ have absolute discriminant at most $D$, for
$D\ge10^6$. For sufficiently large $D$ the constant $8$ can be
replaced by $3$. The degree and the Galois group are unrestricted.
Our estimate for relative extensions is uniform in the ground field.
It gives a polynomial bound, summed over all degrees $n$, for the
fields with at least $\log(2n)$ automorphisms.
The proof prescribes residues of short generators at the primes
above $2$. Interpolation modulo powers of the resulting ideals
forces divisibility of an evaluation determinant. This bounds the
number of generating tuples with the same local data.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Fix an algebraic closure $\overline{\Q}\subset\C$. Write $\Delta_F$
for the discriminant of a number field $F$ and
$\rd_F=|\Delta_F|^{1/[F:\Q]}$ for its root discriminant. We count
subfields of $\overline{\Q}$, including $\Q$, by setting
\[
 N(D)=\#\{F\subset\overline{\Q}\mid [F:\Q]<\infty,\ |\Delta_F|\le D\}.
\]
We use the discriminant of $F$ itself, including when $F/\Q$ is
nonnormal. All logarithms are natural unless a base is displayed.

\begin{theorem}\label{thm:all}
For every real $D\ge10^6$,
\[
                         N(D)\le D^{8\log\log D}.
\]
As $D\to\infty$ we have
\[
              \log N(D)\le 2.98\,\log D\,\log\log D+O(\log D).
\]
In particular, $N(D)\le D^{3\log\log D}$ for all sufficiently large $D$.
\end{theorem}

In the same range $D\ge10^6$, Lemke Oliver
\cite[Corollary~1.9]{LO} proved $N(D)-1\le 2D^{9(\log\log D)^3}$.
Theorem~\ref{thm:all} reduces the power of $\log\log D$ in the
exponent from three to one. Belolipetsky
\cite[\S 6.6, Conjecture~1]{BEV} asked for a bound by a fixed power
of $D$ for the number of isomorphism classes. This is equivalent to
such a bound for $N(D)$, since each isomorphism class contributes
at most $[F:\Q]\ll\log(2D)$ fields by Minkowski's bound. A strict
cutoff can be accommodated by replacing $D$ by $2D$.

For a number field $K\subset\overline{\Q}$ of degree $k$, define
\[
 N_{K,m}(D)=\#\{F\subset\overline{\Q}\mid K\subseteq F,\
                    [F:K]=m,\ |\Delta_F|\le D\}.
\]
Our main estimate holds uniformly as $K$ varies.

\begin{theorem}\label{thm:relative}
Let $m\ge2$ and $t=\lceil\log_2m\rceil+1$. For $D\ge10^6$,
\begin{equation}\label{eq:explicit}
           N_{K,m}(D)\le D^{1.05+3.86t}.
\end{equation}
For every $D\ge1$,
\begin{equation}\label{eq:uniform}
      \log(1+N_{K,m}(D))\le
             2.98\,(\log m)\log D+O(\log(2D)),
\end{equation}
with an absolute implied constant.
\end{theorem}

In absolute degree $n=km$ the number of these extensions with
$\rd_F\le R$ is at most $\exp(O_R(n\log(2m)))$, by taking $D=R^n$.
Uniformity in $K$ also gives the following consequence.

\begin{corollary}\label{cor:aut}
Fix $\lambda>0$. The number of fields $F$ counted by $N(D)$ with
\[
             |\Aut_{\Q}(F)|\ge\lambda\log(2[F:\Q])
\]
is at most $(2D)^{O_\lambda(1)}$.
\end{corollary}

Section~\ref{sec:towers} gives the corresponding estimate over
arbitrary ground fields and extends it to towers.
The general polynomial bound remains open.

\subsection*{Comparison with earlier results}
In the appendix to \cite[\S A.1]{BEV}, Ellenberg and Venkatesh
bounded the logarithm of the number of isomorphism classes over
all degrees by $(\log D)\exp(O(\sqrt{\log\log D}))$.
For degree $n\ge6$, Lemke Oliver and Thorne
\cite[Theorem~1.1]{LOT} gave the bound $\ll_n D^{c(\log n)^2}$.
Lemke Oliver's uniform version
\cite[Theorem~1.8]{LO} gives, for $n\ge3$,
\begin{equation}\label{eq:LO}
 N_{\Q,n}(D)\le
 (2n^3)^{1.847\,n(\log n)^2}D^{1.487(\log n)^2}.
\end{equation}
Put $A=\log D$. When $n\asymp A$, the logarithm of the first factor
in \eqref{eq:LO} alone has order $A(\log A)^3$.
In \eqref{eq:explicit} the logarithm of the entire bound is
$O(A\log A)$. This range of degrees occurs, for example, in an
infinite tower unramified at all finite primes over a fixed number
field $E$. At every level $F$ one has $\log|\Delta_F|=[F:\Q]\log\rd_E$.

Lemke Oliver \cite[Theorems~1.1 and~1.2]{LOG} obtained asymptotics
over all degrees for Galois extensions and for extensions ordered
by the discriminant of their normal closure. For fixed $n$, the formal theorem of
Alp\"oge, Anonymous and Claude \cite{AAC} gives
$N_{\Q,n}(D)\ll_{n,\epsilon}D^{1+\epsilon}$ for every $\epsilon>0$.
Its explicit constant involves five iterated exponentials in a
parameter growing with $n$. Goel \cite[Corollary~1.3(i)]{Goe}
deduces the same qualitative estimate for fixed $n$ from a truncated
Vojta inequality for points of bounded degree. Neither estimate
gives a bound of the order in Theorem~\ref{thm:all} when $n\asymp A$.

A related use of local data occurs in Couveignes
\cite[Theorem~4]{Cou}. For $n$ sufficiently large he recovers
the isomorphism class of $F$ from a model of bit length
$O(n(\log n)^2(\log n+\log\rd_F))$. In our argument the local
data need only restrict the number of possible fields. This allows
us to work throughout at the rational prime $2$, with arbitrary
ramification.

\subsection*{Outline of the proof}
We associate to each $F/K$ many tuples $y\in\OO_F^t$ with
$F=K(y)$ and all conjugates of the entries bounded by $H$, where
$H\asymp D^{1/n}$. The multiplicity comes from Poisson summation
in specified residue classes modulo $2\OO_F$.

At each place of $K$ above $2$, the first few entries of a tuple
distinguish a local factor. The remaining entries represent
successive squares of a generator of its ring of integers, modulo
$2$. We allow the dividing point to depend on the factor.
For $a=2\log_2 H+O(1)$ the resulting
data modulo $2^a$ take $O(ant)=O((n+\log D)\log(2m))$ bits.

The key is to bound the number of tuples giving the same data.
For every $q\ge1$, a polynomial of arbitrarily large degree can be
replaced on these tuples, modulo $2^{aq}$, by one of degree at most
$t+2q-2$. The slope $2$ is independent of the degree, the splitting
type and the ramification. We apply this to the columns of an
evaluation determinant, in the spirit of the determinant method
\cite{HB}. A column of degree $d>t$ contributes a power of $2$
of exponent at least $a(d-t)/2$. At infinity its entries are
bounded by $H^d$. With $2^{a/2}$ slightly larger than $H$,
this comparison bounds the number of rows and hence the number
of tuples. Dividing by the number of admissible tuples per field
then improves the constants in the count.

\section{Short representatives modulo two}\label{sec:short}

For $x$ in a number field let $\house{x}$ be the largest modulus of
its conjugates. We need a lower bound in \emph{every} residue class,
since the classes will be chosen separately at each place above $2$.

\begin{lemma}\label{lem:poisson}
Let $F$ have degree $n$ over $\Q$ and let $H\ge(10/3)\rd_F$.
For each $w\in\OO_F$ we have
\begin{equation}\label{eq:reps}
    \#\{y\in w+2\OO_F\mid\house{y}\le H\}
       \ge (1-\theta^n)\frac{(3H/8)^n}{\sqrt{|\Delta_F|}},
\end{equation}
where $\theta=(2+1/(3(5/6)^2))/(\pi(5/6))<0.948$.
\end{lemma}

\begin{proof}
Write $\rho=\rd_F$. Embed $\OO_F$ as a lattice $\Lambda\subset\R^n$
using the real embeddings and, for one embedding from each complex
pair, $\sqrt{2}$ times the real and imaginary parts. Its covolume is
$\sqrt{|\Delta_F|}$. Group the coordinates by archimedean place $v$,
with $d_v=1$ or $2$ coordinates in each group. Write $|\xi_v|_\infty$
for their maximum absolute value.

For every $0\ne\xi\in\Lambda^*$ we have
\begin{equation}\label{eq:dual}
                 \prod_v|\xi_v|_\infty^{d_v}\ge\rho^{-n}.
\end{equation}
Indeed, the Euclidean dual lattice is the image of the trace dual
$\OO_F^\vee$, with the sign of each imaginary coordinate reversed.
If $\xi$ corresponds to $\beta$, the largest coordinate in a complex
pair has absolute value at least $|\sigma_v(\beta)|$. Thus the
product is at least $|\N_{F/\Q}(\beta)|$. The inclusion
$\beta\OO_F\subseteq\OO_F^\vee$ and
$[\OO_F^\vee:\OO_F]=|\Delta_F|$ give \eqref{eq:dual}.

Set $\ell=H/4$ and $u=\ell/\rho\ge5/6$. Let $g$ be the convolution
of four copies of the indicator of $[-1/2,1/2]$, and put
\[
        f(x)=\prod_{j=1}^n\ell^{-1}g(x_j/\ell),
        \qquad \widehat g(s)=
             \left(\frac{\sin\pi s}{\pi s}\right)^4 .
\]
We take the value at zero by continuity. In each group $v$ choose
a coordinate of maximal absolute value. Use $d_v$ of its four
sinc factors in this group. Over all the groups, these factors
contribute at most
$\prod_v(\pi\ell|\xi_v|_\infty)^{-d_v}\le(\pi u)^{-n}$ by \eqref{eq:dual}.
At least two factors remain in every coordinate. Therefore
\[
 |\widehat f(\xi)|\le
       (\pi u)^{-n}\prod_{j=1}^n
          \min\{1,(\pi u|\rho\xi_j|)^{-2}\}
             \qquad (0\ne\xi\in\Lambda^*),
\]
where a zero coordinate contributes $1$.

By \eqref{eq:dual} applied to differences, each half-open unit cube
with integral vertices contains at most one point of $\rho\Lambda^*$.
Taking the supremum on each unit interval in each coordinate gives
\begin{equation}\label{eq:dual-sum}
 \sum_{0\ne\xi\in\Lambda^*}|\widehat f(\xi)|
 \le\left(\frac{2+2(\pi u)^{-2}\sum_{j\ge1}j^{-2}}{\pi u}\right)^n
 =\left(\frac{2+1/(3u^2)}{\pi u}\right)^n\le\theta^n.
\end{equation}

For a representative $w\in\OO_F$, Poisson summation now yields
\[
 \sum_{x\in\Lambda}f(x+w/2)
       \ge\frac{1-\theta^n}{\sqrt{|\Delta_F|}} .
\]
Here $w$ denotes also its image in $\R^n$. The periodization of $f$
is continuous since $f$ is continuous with compact support, and
\eqref{eq:dual-sum} gives absolute convergence of its Fourier series.
Each nonzero summand gives an element $2x+w$ of the required class
with all real coordinates bounded by $4\ell=H$. Our scaling gives
the same bound for the modulus at a complex place. Finally,
$g$ is the convolution of $(1-|s|)_+$ with itself, so
$\sup g=\int_{-1}^{1}(1-|s|)^2\,ds=2/3$ by Cauchy--Schwarz.
Each summand is at most $(2/(3\ell))^n$, proving \eqref{eq:reps}.
\end{proof}

\section{Local data of generating tuples}\label{sec:local}

Fix $K,m,D$ as in Theorem~\ref{thm:relative}, and put
\[
      n=km,\qquad t=\lceil\log_2m\rceil+1,\qquad
      H\ge(10/3)D^{1/n}.
\]
Let $a$ be a positive integer. For the moment, fix a field $F$
counted by $N_{K,m}(D)$. At each $v\mid 2$ of $K$ write
\[
   B_v=\OO_{K_v},\qquad F\otimes_K K_v=\prod_{i=1}^{s_v}E_i,
   \qquad A_i=\OO_{E_i},\qquad d_i=[E_i:K_v].
\]
The factors are numbered once for each $F$ and $v$, including
separate occurrences of isomorphic factors. We suppress $v$ on the
right. In particular, $\sum_i d_i=m$ at each place.

\subsection*{Local power bases}
Choose $\xi_i$ such that $1,\xi_i,\ldots,\xi_i^{d_i-1}$ is a
$B_v$-basis of $A_i$. We recall why this is possible. Let $e,f$
be the ramification index and residue degree of $E_i/K_v$.
Lift the minimal polynomial of a generator of the residue extension
to a monic polynomial $G\in B_v[X]$. By separability and Hensel's
lemma it has a root $\alpha\in A_i$ lifting the generator, with
$G'(\alpha)$ a unit. If $\pi_i$ is a uniformizer of $E_i$, put
$\xi_i=\alpha+\pi_i$. Then $G(\xi_i)$ is a uniformizer. The elements
\[
       \xi_i^rG(\xi_i)^j\qquad(0\le r<f,\ 0\le j<e)
\]
give a basis of $A_i/\mathfrak m_v A_i$ over $B_v/\mathfrak m_v$,
as one sees on the successive quotients of the powers of $(\pi_i)$.
Here $\mathfrak m_v$ is the maximal ideal of $B_v$.
Their leading degrees $r+fj$ run from $0$ to $d_i-1$, so the
ordinary powers of $\xi_i$ give an integral basis as well.
The same holds for any $x\equiv\xi_i\bmod 2A_i$ since
$2A_i\subseteq\mathfrak m_v A_i$.

\subsection*{Residue classes}
Set $r_i=\lceil\log_2d_i\rceil$. Assign each factor a binary word
$b_i$ of length $t-r_i$ such that no word is a prefix of another.
Indeed,
\[
                        \sum_i2^{r_i}\le 2m\le 2^t.
\]
Order the factors by decreasing $r_i$, breaking ties by index.
In the list $0,\ldots,2^t-1$ give each successive factor the next
block of $2^{r_i}$ integers. Its starting point is a multiple of
$2^{r_i}$. The binary expansions of length $t$ in the block share
a prefix of length $t-r_i$, which we take as $b_i$. This rule
depends only on the ordered list of degrees.

Write $Y=(Y_1,\ldots,Y_t)$. In factor $i$ denote the first $t-r_i$
variables by $U$ and the others by $V_0,\ldots,V_{r_i-1}$.
We require the projection of $y\in\OO_F^t$ to $A_i^t$ to satisfy
\begin{equation}\label{eq:class}
       U\equiv b_i,\qquad V_j\equiv\xi_i^{\,2^j}\pmod{2A_i}
                        \quad(0\le j<r_i).
\end{equation}
For $d_i=1$ the whole word is used and there are no $V_j$.
For example, when $m=7$ and the degrees at $v$ are $(4,2,1)$,
the prefixes are $00$, $010$ and $0110$. The same four entries
of $y$ therefore have the three reductions
\[
    (0,0,\xi_1,\xi_1^2),\qquad (0,1,0,\xi_2),\qquad (0,1,1,0)
\]
in the respective factors modulo $2$. In particular, the third
entry represents a power in the first factor and a digit in the
other two.

The prescriptions at all $v\mid2$ specify one class
modulo $2\OO_F$ in each coordinate, since
\[
       \OO_F/2\OO_F\simeq\prod_{v\mid2}\prod_i A_i/2A_i .
\]
Call a tuple \emph{admissible} if it satisfies \eqref{eq:class}
and $\house{y_j}\le H$ for all $j$. By Lemma~\ref{lem:poisson},
each $F$ supplies at least
\begin{equation}\label{eq:many}
        B^t\quad\text{admissible tuples},\qquad
        B=(1-\theta^n)\frac{(3H/8)^n}{\sqrt D}.
\end{equation}

Every admissible tuple generates $F$ over $K$. To see this, fix
one $v\mid2$. The polynomial
\[
     L_i(Y)=\prod_{j:\,b_{i,j}=1}Y_j
                      \prod_{j:\,b_{i,j}=0}(1-Y_j)
\]
takes the value $1$ in factor $i$ and $0$ in all other factors
modulo $2$, by the prefix property. For $r_i>0$ use
$L_i(Y)V_0^j$ for $0\le j<d_i$, with $V_0$ as in factor $i$.
For $r_i=0$ use $L_i(Y)$ alone. Their values at $y$ reduce to a
basis modulo $\mathfrak m_v$, so they span $F\otimes_K K_v$ over
$K_v$. Thus $K(y)=F$.

\subsection*{The record of a tuple}
At each $v\mid2$ first record the ordered list $(d_i)_i$.
For $r_i>0$ put $x=V_0$ and form the vector of $t-1$ polynomials
\[
          T_i=\bigl(U-b_i,\ (V_{j+1}-V_j^2)_{0\le j<r_i-1}\bigr).
\]
Here $x=Y_{t-r_i+1}$, so $x(y)$ in $A_i$ gives a power basis over
$B_v$ by \eqref{eq:class}. Record the nonleading coefficients of
its monic minimal polynomial over $K_v$ and the coordinates of the
entries of $T_i(y)$ in this power basis, all modulo $2^aB_v$. With fixed representatives
of the residue classes, these give a monic polynomial $P_i(X)$ of
degree $d_i$ and a vector $Q_i(X)$ of polynomials of degree $<d_i$.
The coefficients of $Q_i$ lie in $2B_v$ by \eqref{eq:class}.
For $r_i=0$ we have $A_i=B_v$. Set $T_i=Y-b_i$ and use just the
constant vector $Q_i$ representing $T_i(y)$ modulo $2^aB_v$.

For each record define ideals of $B_v[Y]$ by
\begin{equation}\label{eq:ideals}
 J_i=\begin{cases}
      (T_i-Q_i(x),\,P_i(x)),&r_i>0,\\
      (T_i-Q_i),&r_i=0.
 \end{cases}
\end{equation}
A vector in this notation contributes all its entries as generators.
In factor $i$ every element of $J_i$ takes a value in $2^aA_i$
at any realization of this record. In particular, for all $q\ge1$,
\begin{equation}\label{eq:vanish}
                R\in J_i^q\quad\Longrightarrow\quad
                  R(y)\in2^{aq}A_i\quad\text{in factor }i.
\end{equation}
The local fields and the original choices of $\xi_i$ may vary among
realizations. The ideals \eqref{eq:ideals} depend only on the record.

\begin{lemma}\label{lem:records}
There are at most $2^{n(2+(a-1)t)}$ records.
\end{lemma}
\begin{proof}
Write $k_v=[K_v:\Q_2]$. The list of degrees has at most $2^{m-1}$
possibilities at each $v$. Since $|B_v/2^aB_v|=2^{ak_v}$, the data
for $r_i>0$ have at most
\[
        2^{k_vd_i(a+(a-1)(t-1))}
            =2^{k_vd_i(1+(a-1)t)}
\]
possibilities. The saving of one digit in each coefficient of $Q_i$
uses its divisibility by $2$. For $r_i=0$ the number is at most
$2^{k_v(a-1)t}$. Multiply over $i$ and $v$, using
$\sum_{v\mid2}k_v=k$ and $\#\{v\mid2\}\le k$.
\end{proof}

\section{Interpolation at all local factors}\label{sec:interpolation}

The next lemma is the reason for using successive squares in
\eqref{eq:class}. Even when a local factor has large degree, increasing
the order of interpolation by one costs at most two in total degree.

\begin{lemma}\label{lem:interpolation}
Fix a record and a place $v\mid2$. For every integer $q\ge1$ the
natural map of $B_v$-modules
\begin{equation}\label{eq:interpolation}
          B_v[Y]_{\le t+2q-2}\longrightarrow
                         \bigoplus_i B_v[Y]/J_i^q
\end{equation}
is surjective. The subscript bounds total degree.
\end{lemma}

\begin{proof}
For $r_i>0$, the variables $x$ and $Z=T_i-Q_i(x)$ are polynomial
coordinates. Indeed, we can recover the $V_j$ successively from
$V_0=x$ and then recover $U$. In these coordinates $J_i=(Z,P_i(x))$.
Expanding in $Z$ gives the module decomposition
\begin{equation}\label{eq:decomp}
       B_v[Y]/J_i^q\simeq
       \bigoplus_{|\alpha|<q} Z^\alpha
                \bigl(B_v[x]/(P_i(x)^{q-|\alpha|})\bigr).
\end{equation}
For $r_i=0$ the monomials of degree $<q$ in $T_i-Q_i$ form a basis.
Thus the target is finite free, since each $P_i$ is monic.
It suffices to prove surjectivity after reduction modulo
$\mathfrak m_v$, by Nakayama's lemma. We now work over the residue
field $\kappa$. The $Q_i$ vanish, and the reductions of the $P_i$
may have repeated roots.

Read the words $b_i$ along a binary tree, one digit at a time, even
when only one branch is present. At a node with $u$ variables still
unused, discard the variables and equations for the common prefix
already read. We prove by induction on $u$ that degree $u+2q-2$
suffices for all the remaining factors, for every $q\ge1$.

\smallskip
\noindent\emph{At a leaf.}
There is one factor and $u=r_i$. If $u=0$, constants suffice.
Otherwise $x=V_0$ and
$Z_j=V_{j+1}-V_j^2$ for $0\le j<u-1$.
In \eqref{eq:decomp} prescribe coefficients in order of increasing
$s=|\alpha|$, from $0$ to $q-1$. At stage $s$ a coefficient of
$Z^\alpha$ is represented by a polynomial in $x$ of degree
$<d_i(q-s)$. For any of its monomials $x^\ell$, write
\[
       \ell=\gamma\,2^{u-1}+\sum_{j=0}^{u-2}\epsilon_j2^j,
                 \qquad\epsilon_j\in\{0,1\}.
\]
Since $\ell<2^u(q-s)$, we have $\gamma\le2(q-s)-1$.
The polynomial
\[
       Z^\alpha V_{u-1}^{\,\gamma}
                      \prod_{j=0}^{u-2}V_j^{\epsilon_j}
\]
has the required term $Z^\alpha x^\ell$ at stage $s$, since
$V_j=x^{2^j}$ modulo $(Z)$. Any error affects only higher stages. The degree
is at most $2s+2(q-s)-1+u-1=u+2q-2$. For $u=1$ the vector $Z$
is empty and the expression is simply $x^\ell$.

\smallskip
\noindent\emph{At an internal node.}
Let $X$ be the next variable and $Y'$ the other $u-1$ variables.
In branch $b\in\{0,1\}$ the remaining ideals have the form
$(X-b,I_i)$ with $I_i\subset\kappa[Y']$. Modulo $(X-b,I_i)^q$
the coefficient of $(X-b)^j$ is specified modulo $I_i^{q-j}$,
for $0\le j<q$.

Proceed in increasing order of $j$. For each nonempty branch $b$,
the induction hypothesis supplies a single polynomial $R_b(Y')$
of degree at most $(u-1)+2(q-j)-2$ that corrects the coefficient
of order $j$ in all factors of that branch. Add
\[
       R_b(Y')\,L_b(X)\bigl(X(X-1)\bigr)^j,\qquad
                  L_0(X)=1-X,\quad L_1(X)=X.
\]
In characteristic two the coefficient multiplying $R_b$ at order
$j$ at $b$ is $1$. At the other digit the multiplier vanishes to
order at least $j+1$. Thus both corrections preserve all earlier
orders and have degree at most
$(u-1)+2(q-j)-2+2j+1=u+2q-2$.
This proves the assertion at the node and hence at the root.
\end{proof}

\section{Counting tuples with the same local data}\label{sec:det}

Write $b=\log 2$ and $h=\log H$.

\begin{proposition}\label{prop:fibre}
Suppose $H\ge(10/3)D^{1/n}$ and $ab-2h\ge b/100$. For any fixed
record, there are at most $(\e^8 H)^t$ pairs $(F,y)$ giving that
record, where $F$ is counted by $N_{K,m}(D)$ and $y$ is admissible.
\end{proposition}

\begin{proof}
Consider a finite nonempty family of distinct such pairs.
The points $y\in\overline{\Q}^{\,t}$ are distinct since $F=K(y)$.
Let $M$ be their number and $L$ the compositum of the fields in the
family. List the monomials in order of increasing total degree and
keep an evaluation column on these points whenever it is independent
over $L$ of the preceding ones. Polynomial functions
separate the points and span all functions on the set, so we obtain
a square matrix with nonzero determinant $\delta$. Write $d_j$ for
the degree of the $j$th retained monomial and $S=\sum_{j=1}^M d_j$.
Every evaluation column of degree $<d_j$ is a linear combination
of earlier retained columns.

\smallskip
\noindent\emph{Divisibility at $2$.}
Fix a place $w\mid2$ of $L$, let $v$ be its restriction to $K$, and normalize
the valuation by $v_w(2)=1$. For each $F$, the homomorphism
$F\otimes_K K_v\to L_w$ induced by the inclusion of $F$ factors
through one of the fields $E_i$. The index $i$ can depend on the
row and on $w$.

For a retained monomial $P$ of degree $d_j>t$, set
$q=\lceil(d_j-t)/2\rceil$. Lemma~\ref{lem:interpolation} supplies
a polynomial $R\in B_v[Y]$ such that
\[
              P-R\in\bigcap_i J_i^q,\qquad
              \deg R\le t+2q-2<d_j.
\]
The inclusion holds for all factors at once. Thus every entry
of the evaluation column of $P-R$ lies in
$2^{aq}\OO_{L_w}$ by \eqref{eq:vanish}.
Extending scalars from $L$ to $L_w$ preserves ranks, so the
column of $R$ lies in the $L_w$-span of the earlier columns.
Subtract it, working from the last column to the first. The
coefficients of these column operations need not be integral.
The determinant is unchanged, and the new entries are the values
of $P-R$, whose divisibility was established above.
Columns with $d_j\le t$ are already integral. It follows that
\begin{equation}\label{eq:divisibility}
       v_w(\delta)\ge
       a\sum_{d_j>t}\left\lceil\frac{d_j-t}{2}\right\rceil
                  \ge\frac a2(S-tM).
\end{equation}

\smallskip
\noindent\emph{Comparison with the archimedean bound.}
The determinant is a nonzero algebraic integer. Since
\[
       v_2(\N_{L/\Q}\delta)
              =\sum_{w\mid2}[L_w:\Q_2]\,v_w(\delta),
\]
the lower bound \eqref{eq:divisibility} applies without any loss
depending on $L$. Under every complex embedding of $L$, column $j$
of the original matrix has Euclidean norm at most $\sqrt M\,H^{d_j}$.
Hadamard's inequality gives
\[
       \frac{ab}{2}(S-tM)
        \le\frac{\log|\N_{L/\Q}\delta|}{[L:\Q]}
        \le hS+\frac M2\log M .
\]
Putting $z=(\log M)/t$ yields
\begin{equation}\label{eq:Supper}
             \frac{S}{Mt}\le 1+\frac{2h+z}{ab-2h}
                        \le 1+\frac{100(2h+z)}{b}.
\end{equation}

The retained monomials have distinct exponent vectors in
$\Z_{\ge0}^t$. For $u>0$, the arithmetic and geometric mean
inequality gives
\[
       M\e^{-uS/M}\le\sum_{j=1}^M\e^{-ud_j}
             \le (1-\e^{-u})^{-t}
             \le (\e^{u/2}/u)^t ,
\]
where $2\sinh(u/2)\ge u$. Taking $u=\e^{1-z}$ gives
\begin{equation}\label{eq:Slower}
                    \frac{S}{Mt}\ge\e^{z-1}-\tfrac12 .
\end{equation}
At $z=8+h$ and $h=\log(10/3)$ the lower bound exceeds $3654$,
whereas the last expression in \eqref{eq:Supper} is less than
$1677$. Along $z=8+h$ the first expression has derivative
$\e^{7+h}>3654$ in $h$ and the second has derivative $300/b<433$.
For fixed $h$ the gap likewise increases as $z$ increases further.
Hence $z<8+h$, as required. The bound holds for every finite family.
\end{proof}

Combining Proposition~\ref{prop:fibre} and Lemma~\ref{lem:records}
with \eqref{eq:many} gives the estimate
\begin{equation}\label{eq:master}
   N_{K,m}(D)\le 2^{n(2+(a-1)t)}(\e^8H)^t
             \left(\frac{\sqrt D}{(1-\theta^n)(3H/8)^n}\right)^t.
\end{equation}
Indeed, we counted all admissible tuples for each field, with its
local choices made once and for all. Distinct tuples in the same
field were counted even when they gave identical records.

\smallskip
\noindent\emph{Multiplicity for a single field.}
Take $D=|\Delta_F|$, $H=(10/3)\rd_F$ and any $a$ satisfying the
hypothesis of Proposition~\ref{prop:fibre}. Even a single field
gives at least $B^t/(\e^8H)^t$ records. For $n$ sufficiently large this is at least
$D^{t/3}$. In fact, $B=(1-\theta^n)(5/4)^n\sqrt D$,
and Minkowski's bound gives $8+\log H=O((\log D)/n)$.
For example, take $K=\Q$ and $F=\Q(2^{1/n})$ with $n$ tending to
infinity. Eisenstein's criterion gives $[F:\Q]=n$, so $t$ tends to
infinity. Thus the number of records realized by all admissible
tuples cannot itself be bounded by a fixed power of $D$.

\section{The uniform estimates}\label{sec:estimates}

Continue to write $A=\log D$, $b=\log2$, and put $r=A/n$,
$c=\log(10/3)$ and $\eta=1/100$. Choose
\begin{equation}\label{eq:parameters}
       a=\left\lceil\frac{2(r+c)}{b}+\eta\right\rceil,\qquad
       h=\frac{a-\eta}{2}\,b,\qquad H=\e^h .
\end{equation}
Then $r+c\le h<r+c+b/2$ and $ab-2h=\eta b$. Increasing $H$
up to this value for the chosen $a$ gives more representatives in
\eqref{eq:many} at no extra cost in the number of records.
For each degree that contributes, \eqref{eq:master} gives
\begin{align}
  \log N_{K,m}(D)
     &\le 2nb+t\bigl(8+h-\log(1-\theta^n)\bigr) \notag\\
     &\quad+nt\left[\left(\frac a2-1+\frac\eta2\right)b
                          +\log(8/3)+\frac r2\right].
                          \label{eq:logcount}
\end{align}

\subsection*{Degree cutoff}
Minkowski's discriminant bound with $r_2$ pairs of complex embeddings
gives
\begin{equation}\label{eq:mink}
       \sqrt D\ge\left(\frac{\pi}{4}\right)^{r_2}
                  \frac{n^n}{n!}\ge\frac{\pi^{n/2}}{2}.
\end{equation}
Here $r_2\le n/2$, and $n^n/n!\ge2^{n-1}$ follows by taking ratios
of successive terms. In particular $n\ll\log(2D)$.
When $D\ge10^6$ we will use
\begin{equation}\label{eq:cutoff}
                              n\le 3A/4 .
\end{equation}
This is immediate for $n\le10$. For $n\ge11$, the trapezoidal rule
for the concave function $\log x$ gives
$\log(n!)\le n\log n-n+1+\tfrac12\log n$. The first inequality
of \eqref{eq:mink} now implies
\[
      A\ge (2+\log(\pi/4))n-\log n-2\ge4n/3,
\]
as $(\log n+2)/n$ decreases for $n\ge11$.

\begin{proof}[Proof of the explicit estimates]
Suppose $D\ge10^6$, so $A>13.8$ and $\log A>2.625$.
Since $a<2(r+c)/b+\eta+1$, the bracket in \eqref{eq:logcount}
is at most
\[
        \tfrac32r+c+\log(8/3)+(\eta-\tfrac12)b
                       <\tfrac32r+1.85 .
\]
Also $8+c+b/2-\log(1-\theta^2)<12$. Hence
\[
 \log N_{K,m}(D)
   \le 2nb+t\bigl(1.5A+1.85n+A/n+12\bigr).
\]
On $2\le n\le3A/4$ the convex function $1.85n+A/n$ takes its
maximum at an endpoint and is at most $1.3875A+4/3$. Since
$2nb<1.05A$ and $1.5+1.3875+(12+4/3)/13.8<3.86$,
we obtain \eqref{eq:explicit}.

Now set $K=\Q$ and $m=n$. Counting $\Q$ as well, there are at most
$A$ contributing degrees. If $A<22$ then \eqref{eq:cutoff} gives
$n\le16$ and $t\le5$. If $A\ge22$, then
\[
            t\le\log_2 A+1+\log_2(3/2)
                     \le 1.443\log A+1.585 .
\]
Summing \eqref{eq:explicit} and taking logarithms gives
\[
 \frac{\log N(D)}{A\log A}\le
 \begin{cases}
 \displaystyle \frac1{13.8}+\frac{1.05+3.86\cdot5}{2.625}<7.83,
                  & A<22,\\[6pt]
 \displaystyle \frac1{22}+\frac{1.05}{\log22}
           +3.86\left(1.443+\frac{1.585}{\log22}\right)<7.94,
                  & A\ge22 .
 \end{cases}
\]
This proves the first assertion of Theorem~\ref{thm:all}.
\end{proof}

\begin{proof}[Proof of the asymptotic estimates]
The first line of \eqref{eq:logcount} is $O(\log(2D))$ by
\eqref{eq:mink}, $t=O(\log(2n))$ and $h=A/n+O(1)$.
In the second line, replacing $t$ by $(\log m)/b$ costs
$O(n+A)=O(\log(2D))$. For $D>1$ the remaining term is
$C(r)A\log m$, where
\begin{equation}\label{eq:coefficient}
         C(r)=\frac1{2b}+
          \frac{a/2-1+\eta/2+\log(8/3)/b}{r}.
\end{equation}

The unconditional discriminant bound in \cite[(2.5)]{Odl} gives
\[
          r\ge \log\rd_F\ge\log(4\pi)+\gamma-o(1)
                  \qquad(n\to\infty),
\]
where $\gamma$ is Euler's constant. Thus $r\ge3.10$ for all
sufficiently large $n$. If $a\le13$, using $a=13$ and $r=3.10$
in \eqref{eq:coefficient} gives $C(r)<2.954$. If $a\ge14$, then
\[
                  r>(a-1-\eta)b/2-c.
\]
Replacing $r$ in the denominator of \eqref{eq:coefficient} by this
lower bound gives a decreasing function of $a$. Indeed, the numerator
is $a/2$ plus a positive constant and the new denominator is $ab/2$
minus a positive constant. At $a=14$ this gives $C(r)<2.972$.
The bounded degrees contribute $O(\log(2D))$ to the logarithm by
\eqref{eq:logcount}. This proves \eqref{eq:uniform}, including the
empty cases, and finishes Theorem~\ref{thm:relative}.

For $K=\Q$, exponentiate \eqref{eq:uniform} and sum the resulting
bounds over $2\le n\le3A/4$. Adding $\Q$ and using $\log n\le\log A$
gives the remaining assertions of Theorem~\ref{thm:all}, since the
logarithm of the number of terms is $O(\log A)$.
\end{proof}

\section{Polynomial bounds in towers}\label{sec:towers}

We give an application of uniformity in the ground field.
For an extension $F/K$ of degree $m$, let $n=km$ and $A=\log D$.
If $|\Delta_F|\le D$, every intermediate field $E$ satisfies
\begin{equation}\label{eq:tower}
            \log|\Delta_E|\le [F:E]^{-1}A
\end{equation}
by the discriminant formula in towers. We use
Theorem~\ref{thm:relative} in the form
\begin{equation}\label{eq:coarse}
          \log(1+N_{K,m}(D))\ll (n+A)\log(2m),
\end{equation}
valid also for $m=1$.

\begin{lemma}\label{lem:galois}
For $m\ge1$ and $D\ge1$ the number of Galois extensions among the
fields counted by $N_{K,m}(D)$ is at most $\exp(O(n+A))$,
with an absolute implied constant.
\end{lemma}

\begin{proof}
We first record a bound for cyclic extensions of prime degree $p$
of a number field $B$ of degree $d$ over $\Q$. For $X\ge1$ their
number with absolute discriminant at most $X$ is bounded by
$\exp(O(d+\log X))$, uniformly in $p$. Indeed, by class field theory
\cite[Ch.~V, \S 3, in particular Theorem~3.27]{Milne}, each is
determined by the kernel of a ray class character with finite
conductor $\mathfrak f$ dividing the relative discriminant.
Thus $\N\mathfrak f\le X$. Including every real place in the modulus,
the ray class group has order at most $2^d h_B\N\mathfrak f$,
where $h_B$ is the class number. There are at most $X^2\zeta_B(2)$
ideals of norm at most $X$. Minkowski's ideal class bound gives
$h_B\le|\Delta_B|\zeta_B(2)$, since every class has an integral
representative of norm at most $\sqrt{|\Delta_B|}$. If any such
extension exists then $|\Delta_B|\le X$. Thus the count is at most
$2^d\zeta_B(2)^2 X^4$, as claimed, since $\zeta_B(2)\le\zeta(2)^d$.

Now suppose $m\ge2$ and let $s=p^a$ be the largest prime power
dividing $m$. Since $m$ divides $\operatorname{lcm}(1,\ldots,s)$,
Chebyshev's estimate gives $\log(2m)\ll s$. For a Galois extension
$F/K$ take $E$ to be the fixed field of a Sylow $p$-subgroup.
It has degree $m/s$ over $K$ and need not be normal over $K$.
By \eqref{eq:tower} and \eqref{eq:coarse} the logarithm of the
number of choices for $E$ is at most
\[
             O\bigl((n+A)\log(2m)/s\bigr)=O(n+A).
\]
A composition series for the Sylow subgroup gives a tower from
$E$ to $F$ of $a$ cyclic steps of degree $p$. The $j$th field
above $E$ has absolute degree $np^j/s$ and discriminant at most
$D^{p^j/s}$. Apply the cyclic bound at each step. The logarithms
sum to $O(n+A)$ since $\sum_{j=1}^a p^j/s\le2$.
\end{proof}

\begin{proposition}\label{prop:towers}
Fix $\lambda>0$. The number of fields $F\supseteq K$ with
$|\Delta_F|\le D$ admitting a tower
\[
   K=F_0\subsetneq F_1\subsetneq\cdots\subsetneq F_j=F,\qquad
   |\Aut_{F_{i-1}}(F_i)|\ge\lambda\log(2m_i),\quad
   m_i=[F_i:F_{i-1}],
\]
is at most $(2D)^{O_\lambda(1)}$, uniformly in $K$ and summed over
all degrees.
\end{proposition}

\begin{proof}
First consider a single step with $[F:K]=m$ and
$r=|\Aut_K(F)|\ge\lambda\log(2m)$. Put $E=F^{\Aut_K(F)}$.
Then $[F:E]=r$ and $F/E$ is Galois. For fixed $r$, the number
of possibilities for $E$ has logarithm
$O((n+A)\log(2m)/r)=O_\lambda(n+A)$ by \eqref{eq:tower}
and \eqref{eq:coarse}. Apply Lemma~\ref{lem:galois} over $E$ and
sum over $r\mid m$. This gives at most $\exp(O_\lambda(n+A))$
possibilities for $F$.

For a tower write $n_i=[F_i:\Q]$. For fixed $m_1,\ldots,m_j$ apply
the single step bound at level $i$ with cutoff $D^{n_i/n}$.
The logarithm of the number of towers is at most
\[
           O_\lambda\left(\sum_{i=1}^j(n_i+An_i/n)\right)
                      =O_\lambda(n+A)
\]
by \eqref{eq:tower} and $\sum_i n_i\le2n$. There are at most
$m^2$ ordered factorizations of $m$ into integers at least two,
by induction on $m$ using $\sum_{d\ge2}d^{-2}<1$.
This extra factor is absorbed in the bound. By \eqref{eq:mink},
summing over all relative degrees gives $(2D)^{O_\lambda(1)}$
fields, uniformly in $K$.
\end{proof}

Taking $K=\Q$ and a single step, and including $\Q$ when applicable,
proves Corollary~\ref{cor:aut}. Proposition~\ref{prop:towers} also
allows any tower whose steps are Galois or have degree at most a
fixed integer $B\ge2$. Indeed, take $\lambda=1/\log(2B)$ and use
$m_i\ge\log(2m_i)$ for the Galois steps.

\end{document}